\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Asymptotically nonexpansive semigroup actions: retractions and a counterexample},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem{letterthm}{Theorem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\LUC}{LUC}
\DeclareMathOperator{\RUC}{RUC}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\id}{id}

\begin{document}
\title[Asymptotically nonexpansive actions]{Asymptotically nonexpansive semigroup actions:\\ retractions and a counterexample}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 29, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematics, proofs and \LaTeX{} source under the contributor's supervision.
The variance argument of Section~\ref{sec:amenable} comes from AI-assisted notes dated December 14, 2026.
The project used OpenAI Codex and Anthropic's Claude, and the notes do not record which of them wrote this argument.
Claude developed the limit semigroup argument and the two examples, searched the literature and prepared the first manuscript and Lean file.
OpenAI Codex revised the proofs and references, allowed sequences depending on the seminorm, proved the assertion about uniformly continuous functions and extended the Lean verification.
The paper has not been independently refereed.}

\begin{abstract}
    An action is asymptotically nonexpansive if each pair of points has a left ideal on which their distance does not increase.
    Muoi and Wong asked whether seven fixed point theorems extend to these actions.
    We prove the two distal cases and disprove the two cases with reversibility and separate continuity.
    Our separable reversible semigroup acts on a norm compact convex subset of $\ell^2$.
    It identifies every pair and has no common fixed point, although every left or right uniformly continuous function on the semigroup is constant.
    All seven answers are positive if some sequence and each of its fixed right translates eventually belong to every closed left ideal, as happens for countable discrete right reversible semigroups.
    We obtain nonexpansive retractions onto the common fixed point sets.
    For jointly continuous actions of left amenable semigroups under the sequence assumption, the retractions commute with continuous affine intertwiners.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{semitopological semigroup} is a semigroup $S$ with a Hausdorff topology in which the maps $s\mapsto st$ and $s\mapsto ts$ are continuous for every $t\in S$.
It is \emph{right reversible} if any two closed left ideals intersect, \emph{left reversible} if any two closed right ideals intersect, and \emph{reversible} if it has both properties.
Ideals are nonempty by definition.
An \emph{action} of $S$ on a Hausdorff space $K$ is a map $S\times K\to K$, $(s,x)\mapsto T_sx$, with $T_sT_t=T_{st}$.
It is \emph{separately} or \emph{jointly continuous} if this map is.
We put $\Fix S=\{x\in K:T_sx=x\text{ for all }s\in S\}$ and call $D\subseteq K$ \emph{invariant} if $T_sD\subseteq D$ for all $s\in S$.

Holmes and Lau \cite{HolmesLau1971} called an action on a subset $K$ of a Banach space \emph{asymptotically nonexpansive} if for all $x,y\in K$ there is a left ideal $I$ of $S$ such that
\begin{equation}\label{eq:HL}
    \norm{T_sx-T_sy}\le\norm{x-y}\qquad(s\in I).
\end{equation}
Here $I$ depends on both points, so a single map $T_s$ need not be nonexpansive and the tails of the action need not be equicontinuous.
They proved that a right reversible $S$ has a common fixed point if the action is separately continuous, $K$ is norm compact and convex, and the action has an additional property (B), namely that $T_{s_\alpha}x\to x$ implies $T_{s_\alpha}T_sx\to T_sx$ for all $s\in S$.
We quote their theorem from \cite[Theorem~3.6]{Lau2010} and \cite[Theorem~1.4]{AmMeNa2016}.
Lau asked whether right reversibility and property (B) may be replaced by amenability \cite[Open Problem~1]{Lau2010}.

Muoi and Wong \cite{MuoiWong2022} studied two smaller classes.
An action is \emph{pointwise eventually nonexpansive} if in \eqref{eq:HL} one can choose $I$ depending only on $x$, and \emph{super asymptotically nonexpansive} if for all $x\in K$ and $t\in S$ one can choose $I\subseteq St$ depending only on $x$ and $t$.
They proved fixed point theorems for these classes in the weak and weak* topologies and asked whether similar results hold for all asymptotically nonexpansive actions \cite[Question~5.5]{MuoiWong2022}.
The question names Theorems~3.1, 3.6, 4.1, 4.2 and 4.4 and Propositions~3.11 and 3.12 of their paper.
Theorems 3.1, 3.6 and 4.1 there concern jointly continuous actions of right reversible left amenable semigroups.
Theorems 4.2 and 4.4 concern distal actions of right reversible semigroups.
Propositions 3.11 and 3.12 concern actions of reversible semigroups.
The answer was known to be positive for compact $S$ \cite[Proposition~2.7]{MuoiWong2022}.
We answer the question for the last two groups and for a large class of semigroups in the first.

\subsection*{Setting}
Throughout, $X$ is a real locally convex Hausdorff space, $K\subset X$ is a nonempty compact convex set, and $\cP$ is a family of lower semicontinuous seminorms on $X$ which separates points, that is, for every $x\ne0$ there is $p\in\cP$ with $p(x)>0$.
All topological notions concerning $K$ refer to the topology of $X$.
We assume that $\cP$ is closed under maxima of finite subfamilies.
The basic examples are
\begin{enumerate}
    \item[(a)] a Banach space with its weak topology and $\cP=\{\norm\cdot\}$,
    \item[(b)] a dual Banach space with its weak* topology and $\cP=\{\norm\cdot\}$,
    \item[(c)] a locally convex space with its weak topology and the family of finite maxima of the seminorms from a family which defines the original topology.
\end{enumerate}
A map $R\colon K\to K$ is $\cP$-\emph{nonexpansive} if $p(Rx-Ry)\le p(x-y)$ for all $x,y\in K$ and $p\in\cP$.
An action of $S$ on $K$ is \emph{asymptotically $\cP$-nonexpansive} if for all $x,y\in K$ and $p\in\cP$ there is a left ideal $I$ of $S$ such that $p(T_sx-T_sy)\le p(x-y)$ for all $s\in I$.
If the maps $s\mapsto T_sx$ are continuous, then $\{s:p(T_sx-T_sy)\le p(x-y)\}$ is closed.
Since the closure of a left ideal is a left ideal, one may then take $I$ closed.
For right reversible $S$ it therefore suffices to verify the condition for a family of seminorms before finite maxima are added.
An action is $\cP$-\emph{distal} if for all $x\ne y$ in $K$ there is $p\in\cP$ with $\inf_{s\in S}p(T_sx-T_sy)>0$.
The set $K$ is $\cP$-\emph{fragmented} if for every nonempty closed $A\subseteq K$, every $p\in\cP$ and $\eps>0$ there is an open set $U$ with $A\cap U\ne\emptyset$ and $\diam_p(A\cap U)\le\eps$.

Weakly compact subsets of locally convex spaces are fragmented by every continuous seminorm.
A weak* compact convex subset of a dual Banach space is norm fragmented if it has the Radon--Nikodým property (RNP) or is norm separable.
See \cite{Namioka1987} and \cite[Lemmas~2.8 and~2.9]{MuoiWong2022}.

A mean on a unital function space on $S$ is a positive linear functional $m$ with $m(1)=1$.
Let $\LUC(S)$ be the space of bounded continuous $h\colon S\to\mathbb R$ for which $s\mapsto h(s\,\cdot)$ is norm continuous.
For $\RUC(S)$ the corresponding map is $s\mapsto h(\,\cdot\,s)$.
We call $S$ \emph{left amenable} if there is a mean $m$ on $\LUC(S)$ such that $m(h(t\,\cdot))=m(h)$ for all $t\in S$ and $h\in\LUC(S)$.

\subsection*{Results}
Write $S^1$ for $S$ with an identity adjoined.
We call a sequence $(a_j)$ in $S$ \emph{cofinal} if for every closed left ideal $I$ of $S$ and every $t\in S^1$ we have $a_jt\in I$ for all sufficiently large $j$.
A semigroup with a cofinal sequence is right reversible.
By Lemma~\ref{lem:cofinal} below, cofinal sequences exist if $S$ is countable, discrete and right reversible, if $S$ is compact and right reversible, if $S$ is a group, and for the additive semigroups $[0,\infty)^n$.

\begin{letterthm}\label{thm:A}
    Let $S$ be a left amenable semitopological semigroup with a jointly continuous action on $K$.
    Suppose that there is a sequence $(a_j)$ in $S$ such that
    \begin{equation}\label{eq:seq}
        \limsup_{j\to\infty}\,\sup_{s\in S}p(T_{sa_j}x-T_{sa_j}y)\le p(x-y)\qquad(x,y\in K,\ p\in\cP).
    \end{equation}
    Then $\Fix S\neq\emptyset$ and there is a $\cP$-nonexpansive retraction $R_K$ of $K$ onto $\Fix S$ which maps every closed convex invariant subset of $K$ into itself.

    For fixed $S$ and $(a_j)$, these retractions can be chosen for all such actions at once so that $UR_K=R_LU$ whenever $U\colon K\to L$ is a continuous affine map with $UT_s=T_sU$ for all $s\in S$.
    If all maps $T_s$ on $K$ are affine, then $R_K$ is affine.

    If $S$ is also right reversible, the sequence in \eqref{eq:seq} may depend on the action and on $p$.
    In this case the compatible choice of retractions only requires that $S$ be fixed.
\end{letterthm}

Condition \eqref{eq:seq} holds for every asymptotically $\cP$-nonexpansive action if $(a_j)$ is cofinal, because $sa_j\in I$ whenever $a_j\in I$.
If all $T_s$ are nonexpansive, then \eqref{eq:seq} is automatic.
For nonexpansive actions on weak* compact convex sets the existence of a nonexpansive retraction is a recent theorem of Wiśnicki \cite[Theorem~A]{Wisnicki2026}, who minimizes a variance over invariant measures.
Our proof also controls variances, but it constructs the retraction directly from averages of convex combinations.
This leads to the asymptotic condition and to the compatibility statement.

\begin{letterthm}\label{thm:B}
    Let $S$ be a right reversible semitopological semigroup, and let $K$ be $\cP$-fragmented.
    Then for every separately continuous, asymptotically $\cP$-nonexpansive and $\cP$-distal action of $S$ on $K$ there is a $\cP$-nonexpansive retraction of $K$ onto $\Fix S\ne\emptyset$ which maps every closed convex invariant subset of $K$ into itself.
\end{letterthm}

\begin{letterthm}\label{thm:C}
    Let $S$ be a left reversible semitopological semigroup with a cofinal sequence, and let $K$ be $\cP$-fragmented.
    Then the conclusion of Theorem~\ref{thm:B} holds for every separately continuous and asymptotically $\cP$-nonexpansive action of $S$ on $K$.

    More generally, suppose $S$ is left reversible and every closed left ideal meets $St$ for each $t\in S$.
    It suffices that the action be separately continuous and satisfy \eqref{eq:seq} with a sequence allowed to depend on $p$.
\end{letterthm}

For nonexpansive actions of left reversible semigroups, the corresponding result without a cofinal sequence is in \cite[Theorems~B and~3.5]{Wisnicki2026}.
The next example shows that a sequence condition cannot simply be dropped for asymptotically nonexpansive actions.

\begin{letterthm}\label{thm:D}
    There are an infinite-dimensional norm compact convex set $Q\subset\ell^2$ and a separable reversible semitopological semigroup $S$ of continuous surjections of $Q$, acting separately continuously, with the following properties.
    \begin{enumerate}
        \item[(i)] for all $x,y\in Q$ the set $\{s\in S:sx=sy\}$ is a closed left ideal of $S$, and in particular it is nonempty,
        \item[(ii)] $S$ has no common fixed point in $Q$.
        \item[(iii)] $\LUC(S)=\RUC(S)=\mathbb R\mathbf{1}$.
    \end{enumerate}
\end{letterthm}

By (i) the left side of \eqref{eq:HL} vanishes on a left ideal depending on the pair.
On $Q$ the norm, weak and weak* topologies coincide.
By (iii) evaluation at the identity gives a multiplicative left invariant mean on $\LUC(S)$ and a multiplicative right invariant mean on $\RUC(S)$.
Thus even with these two means one cannot replace joint continuity by separate continuity in the three left amenable cases of the question.
There is no left invariant mean on all of $C_b(S)$, as we show in Remark~\ref{rem:mean}.

\begin{corollary}\label{cor:question}
    For asymptotically nonexpansive actions the following hold.
    \begin{enumerate}
        \item[(i)] The analogues of \cite[Theorems~4.2 and 4.4]{MuoiWong2022} are true, and the separability of $S$ in the latter is not needed.
        \item[(ii)] The analogues of \cite[Propositions~3.11 and 3.12]{MuoiWong2022} are false.
        They are true if $S$ has a cofinal sequence.
        \item[(iii)] The analogues of \cite[Theorems~3.1, 3.6 and 4.1]{MuoiWong2022} are true if $S$ has a cofinal sequence, and then neither the norm separability of $K$ in Theorem~3.6 nor the RNP in Theorem~4.1 is needed.
    \end{enumerate}
\end{corollary}

We do not know whether the restriction in (iii) can be removed.
Section~\ref{sec:sequence} shows that the averaging estimate behind Theorem~\ref{thm:A} fails without it.

Theorem~\ref{thm:D} also shows that property (B) cannot be omitted from the theorem of Holmes and Lau, even for reversible $S$.
For semigroups which are not left reversible this is clear already from the two constant maps $0$ and $1$ of $[0,1]$.
They form a semigroup whose only left ideal is the whole semigroup, and they have no common fixed point.
By Theorem~\ref{thm:C}, property (B) can be omitted for all countable discrete reversible semigroups.
This gives a positive answer to Lau's question for countable discrete amenable semigroups, since a two-sided invariant mean on $\ell^\infty(S)$ assigns mass one to each left or right ideal.
For general semitopological semigroups the meaning of amenability matters.
Theorem~\ref{thm:D} gives a negative answer if one asks only for the two means on $\LUC(S)$ and $\RUC(S)$.
It does not settle the question with a two-sided invariant mean on $C_b(S)$ as in \cite{AmMeNa2016}.
Aminpour, Dianatifar and Nasr-Isfahani \cite{AmDiNa2018} studied strong left amenability in terms of the LMC compactification.
We have seen only their abstract.
Saeidi, Golkar and Forouzanfar \cite[Theorem~2.3]{SaGoFo2018} obtained common fixed points for reversible semigroups under an estimate uniform over a part of an orbit.
Remark~\ref{rem:type} explains why their hypothesis fails here.

For the powers of one map we obtain the following retraction statement.
Existence of a fixed point alone follows from the Schauder--Tychonoff theorem.

\begin{corollary}\label{cor:single}
    Let $T\colon K\to K$ be continuous with $\limsup_np(T^nx-T^ny)\le p(x-y)$ for all $x,y\in K$ and $p\in\cP$.
    Then there is a $\cP$-nonexpansive retraction of $K$ onto the set of fixed points of $T$ which maps every closed convex set $D\subseteq K$ with $TD\subseteq D$ into itself.
\end{corollary}

This is Theorem~\ref{thm:A} for the additive semigroup of positive integers and $a_j=j$.
The iterates of $T$ need not have Lipschitz constants close to one.
For example, let $K=\{x\in\ell^2:x_1^2/4+\sum_{i\ge2}x_i^2\le1\}$ with the weak topology and $T(x_1,x_2,\dots)=(2x_2,x_3,x_4,\dots)$.
Then $TK\subseteq K$ and $\norm{T^nx}\to0$ for every $x\in K$, while every $T^n$ has Lipschitz constant $2$.
For two commuting continuous maps no statement of this kind can hold without a metric condition, because there are commuting continuous self-maps of $[0,1]$ without a common fixed point \cite{Boyce1969,Huneke1969}.

Section~\ref{sec:prelim} contains preliminaries.
Theorem~\ref{thm:A} is proved in Section~\ref{sec:amenable}.
In Section~\ref{sec:limit} we replace the action by a compact semigroup of nonexpansive maps and reduce Theorems~\ref{thm:B} and~\ref{thm:C} to a compactness statement, which is proved in Sections~\ref{sec:distal} and~\ref{sec:reversible}.
Section~\ref{sec:counterexample} contains the proof of Theorem~\ref{thm:D}.

\section{Preliminaries}\label{sec:prelim}

We first list the semigroups to which the results with a cofinal sequence apply.

\begin{lemma}\label{lem:cofinal}
    A semitopological semigroup with a cofinal sequence is right reversible.
    A cofinal sequence exists in each of the following cases.
    \begin{enumerate}
        \item[(i)] $S$ is countable, discrete and right reversible.
        \item[(ii)] $S$ is compact and right reversible.
        \item[(iii)] $S$ is a group.
        \item[(iv)] $S$ is commutative and there is a sequence $(a_j)$ in $S$ such that for every $a\in S$ we have $a_j\in\overline{Sa}$ for all sufficiently large $j$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    If $(a_j)$ is cofinal, then two closed left ideals both contain $a_j$ for large $j$.

    (i) Let $S=\{s_1,s_2,\dots\}$.
    For $s,t\in S$ the set $\{r\in S:rt\in Ss\}$ is a left ideal, and it is nonempty since $St\cap Ss\ne\emptyset$.
    Finitely many left ideals of $S$ have a common element, so we may choose $a_j\in\bigcap_{i\le j}Ss_i$ with $a_js_k\in Ss_i$ for all $i,k\le j$.
    Every left ideal contains some $Ss_i$.

    (ii) The closed left ideals of $S$ have the finite intersection property, so their intersection $L$ is nonempty and is the smallest closed left ideal.
    For $r\in L$ the set $Sr$ is compact, hence it is a closed left ideal contained in $L$, and $Sr=L$.
    Thus $L$ is a minimal left ideal.
    For $t\in S$ the set $Lt$ is a compact left ideal, so $L\subseteq Lt$ and $J=\{r\in L:rt\in L\}$ is nonempty.
    Since $J$ is a left ideal contained in $L$, it equals $L$, that is, $Lt\subseteq L$.
    Hence the constant sequence $a_j=a\in L$ is cofinal.

    (iii) The only left ideal of a group is the group, so every sequence is cofinal.

    (iv) A closed left ideal $I$ contains $\overline{Sa}$ for every $a\in I$, and $a_jt=ta_j\in I$ if $a_j\in I$.
\end{proof}

Case (iv) covers $([0,\infty)^n,+)$ with $a_j=(j,\dots,j)$.

If every closed left ideal meets $St$ for each $t\in S$, then $S$ is right reversible, since each left ideal contains some $St$.
The intersection condition holds if there is a cofinal sequence, since $a_jt\in I$ eventually for every closed left ideal $I$.
It also holds for every discrete right reversible semigroup.

The following example distinguishes the two sequence conditions in Theorems~\ref{thm:A} and~\ref{thm:C}.
For an uncountable set $D$ let $S$ be the discrete additive monoid of finitely supported maps $D\to\{0,1,\dots\}$.
On $K=[0,1]^D$ with the product topology use the seminorms $p_F(x)=\max_{i\in F}\abs{x_i}$ for finite nonempty $F\subset D$.
These seminorms are continuous, so $K$ is fragmented.
Put
$$
    (T_sx)_i=f^{s_i}(x_i),\qquad f(u)=\max\{0,2u-3/2\}.
$$
This is a jointly continuous action of a commutative semigroup.
Since $f^2=0$, the constant sequence $a_j=2\mathbf1_F$ works in \eqref{eq:seq} for $p_F$.
For any single sequence $(a_j)$ there is an $i$ outside all its supports.
Taking $s=\mathbf1_{\{i\}}$ and two points with $i$th coordinates $1$ and $3/4$ shows that \eqref{eq:seq} fails for $p_{\{i\}}$.
In particular there is no cofinal sequence.

\begin{lemma}\label{lem:seminorms}
    Every $p\in\cP$ is bounded on $K-K$, and
    $$
        p(x)=\sup\{\varphi(x):\varphi\in X',\ \abs\varphi\le p\}\qquad(x\in X).
    $$
\end{lemma}

\begin{proof}
    The compact set $K$ is the union of the closed sets $\{x\in K:p(x)\le n\}$.
    By Baire's theorem there are $n$, $x_0\in K$ and an open neighborhood $V$ of $0$ with $p\le n$ on $(x_0+V)\cap K$.
    Since $K$ is bounded, $\lambda(K-x_0)\subseteq V$ for some $\lambda\in(0,1)$.
    For $x\in K$ the point $x_0+\lambda(x-x_0)$ lies in $(x_0+V)\cap K$, so $p(x-x_0)\le2n/\lambda$.
    The formula is the bipolar theorem for the closed absolutely convex set $\{p\le1\}$.
\end{proof}

We denote by $K^K$ the compact space of all maps $K\to K$ with the topology of pointwise convergence.
It is a convex subset of the locally convex space $X^K$.
For $p\in\cP$ and $x\in K$ the function
$$
    p_x(R-R')=p(Rx-R'x)
$$
is a lower semicontinuous pseudometric on $K^K$.
An action of $S$ on $K$ induces an action on $K^K$ by $R\mapsto T_s\circ R$, which is separately or jointly continuous if the original action is.

\section{Amenable semigroups}\label{sec:amenable}

In this section we prove Theorem~\ref{thm:A}.
Let $m_0$ be a left invariant mean on $\LUC(S)$, and extend it to a mean on the space of all bounded functions on $S$, denoted again by $m_0$.
Fix a free ultrafilter $\cU$ on $\N$.
When the sequence $(a_j)$ is common to all actions and seminorms, let $\mathcal V$ be the image of $\cU$ under $j\mapsto a_j$.
For the stronger assertion with right reversible $S$, instead take an ultrafilter $\mathcal V$ on $S$ containing every closed left ideal.
It exists by the finite intersection property and is independent of the actions and sequences.
For bounded $h\colon S\to\mathbb R$ put
$$
    m(h)=\lim_{b\to\mathcal V}m_0(h(\,\cdot\,b)).
$$
Right translations preserve $\LUC(S)$ and commute with left translations, so the restriction of $m$ to $\LUC(S)$ is left invariant.
We write $m_s(h(s))$ for $m(h)$.

For any sequence $(a_j)$ used in the relevant version of the theorem put
\begin{equation}\label{eq:ideals}
    I_n=\overline{\bigcup_{j\ge n}Sa_j}.
\end{equation}
These are decreasing closed left ideals, and $m(\mathbf1_{I_n})=1$ for each $n$.
Indeed, $Sb\subseteq I_n$ for $\mathcal V$-almost every $b$, in the first case because $Sa_j\subseteq I_n$ for $j\ge n$ and in the second because $I_n\in\mathcal V$.

Let $Z$ be a compact Hausdorff space with a jointly continuous action $(T_s)$ of $S$.
For $F\in C(Z)$ the map $s\mapsto F\circ T_s$ is norm continuous, because the action is jointly continuous and $Z$ is compact.
Hence for every finite positive Radon measure $\nu$ on $Z$ the function $s\mapsto\int F\circ T_s\,d\nu$ belongs to $\LUC(S)$, and
$$
    \int F\,d(A\nu)=m_s\Bigl(\int F\circ T_s\,d\nu\Bigr)\qquad(F\in C(Z))
$$
defines a positive Radon measure $A\nu$ of the same mass as $\nu$.
It is invariant, that is, $(T_t)_\#A\nu=A\nu$ for $t\in S$.
The map $A$ commutes with images under equivariant continuous maps.
If $\nu$ is concentrated on a closed invariant set, then so is $A\nu$.

\begin{lemma}\label{lem:cost}
    Let $G\colon Z\to[0,\infty)$ be bounded and lower semicontinuous with $\limsup_j\sup_{s\in S}G(T_{sa_j}z)\le G(z)$ for all $z\in Z$, where the sequence satisfies $m(\mathbf1_{I_n})=1$ for the ideals in \eqref{eq:ideals}.
    Then $\int G\,d(A\nu)\le\int G\,d\nu$ for every finite positive Radon measure $\nu$ on $Z$.
\end{lemma}

\begin{proof}
    Let $F\in C(Z)$ with $F\le G$, and put $g_n(z)=\sup_{s\in I_n}F(T_sz)$.
    The functions $g_n$ are lower semicontinuous, uniformly bounded and decreasing.
    By continuity in $s$, $g_n(z)=\sup_{j\ge n}\sup_{s\in S}F(T_{sa_j}z)$, so $\lim_n g_n\le G$.
    For every $n$ we have
    $$
        \int F\,d(A\nu)\le\sup_{s\in I_n}\int F\circ T_s\,d\nu\le\int g_n\,d\nu,
    $$
    since $m(\mathbf1_{I_n})=1$.
    Bounded convergence now gives $\int F\,d(A\nu)\le\int G\,d\nu$.
    The integral of a bounded lower semicontinuous function with respect to a Radon measure on a compact space is the supremum of the integrals of its continuous minorants.
\end{proof}

Only the bounded convergence step uses countability.
The mean is the same for all the costs, even when their sequences differ in the right reversible case.

We apply this to $Z=K^K$ and to $Z=K^K\times K^K$ with the diagonal action.
For $n\ge1$ let $H_n\colon K^K\to K^K$ be the continuous map
$$
    H_n(R)=\frac1n\id+\Bigl(1-\frac1n\Bigr)R.
$$
Put $\mu_1=A\delta_{\id}$ and $\mu_n=A\bigl((H_n)_\#\mu_{n-1}\bigr)$ for $n\ge2$.
All $\mu_n$ are invariant probability measures on $K^K$.

\begin{lemma}\label{lem:lipschitz}
    For all $x,y\in K$, $p\in\cP$ and $n\ge1$ we have $\int p(Rx-Ry)^2\,d\mu_n(R)\le p(x-y)^2$.
\end{lemma}

\begin{proof}
    By \eqref{eq:seq} the function $G(R)=p(Rx-Ry)^2$ satisfies the assumption of Lemma~\ref{lem:cost}.
    For $n=1$ the lemma gives $\int G\,d\mu_1\le G(\id)=p(x-y)^2$.
    For $n\ge2$ the convexity of the square gives
    $$
        \int G\,d\mu_n\le\int G(H_nR)\,d\mu_{n-1}(R)\le\frac1np(x-y)^2+\Bigl(1-\frac1n\Bigr)\int G\,d\mu_{n-1},
    $$
    and the claim follows by induction.
\end{proof}

\begin{lemma}\label{lem:variance}
    There are finite positive Radon measures $\Lambda_n$ on $K^K\times K^K$ such that for all $n\ge1$
    \begin{equation}\label{eq:var}
        \Var_{\mu_n}F\le\int(F(R)-F(R'))^2\,d\Lambda_n(R,R')\qquad(F\in C(K^K)),
    \end{equation}
    and for all $x\in K$ and $p\in\cP$, with $D_p=\sup_{y,z\in K}p(y-z)$,
    \begin{equation}\label{eq:rate}
        \int p(Rx-R'x)^2\,d\Lambda_n(R,R')\le\frac{D_p^2}n.
    \end{equation}
\end{lemma}

\begin{proof}
    Let $\Lambda_1$ be one half of the Radon product of $\mu_1$ with itself.
    Then \eqref{eq:var} is an equality and the left side of \eqref{eq:rate} is at most $D_p^2/2$.
    For $n\ge2$ put
    $$
        \Lambda_n=A\bigl((H_n\times H_n)_\#\Lambda_{n-1}+(H_n\times\id)_\#(\Delta_\#\mu_{n-1})\bigr),\qquad\Delta(R)=(R,R).
    $$
    Let $F\in C(K^K)$, put $c=\int F\,d\mu_{n-1}$, and for $s\in S$ let $f_s=F\circ T_s$ and $g_s=F\circ T_s\circ H_n$.
    Since $\mu_{n-1}$ is invariant, $\int f_s\,d\mu_{n-1}=c$ for every $s$.
    Therefore
    \begin{align*}
        \int(g_s-c)^2\,d\mu_{n-1}
         & =\Var_{\mu_{n-1}}g_s+\Bigl(\int(g_s-f_s)\,d\mu_{n-1}\Bigr)^2                                      \\
         & \le\int(g_s(R)-g_s(R'))^2\,d\Lambda_{n-1}(R,R')+\int(g_s-f_s)^2\,d\mu_{n-1}
    \end{align*}
    by the induction hypothesis for $g_s$.
    Applying $m_s$ we obtain on the left $\int(F-c)^2\,d\mu_n\ge\Var_{\mu_n}F$, and on the right the integral in \eqref{eq:var}.

    Let $\gamma_n$ denote the left side of \eqref{eq:rate}.
    The function $G(R,R')=p(Rx-R'x)^2$ satisfies the assumption of Lemma~\ref{lem:cost} for the diagonal action by \eqref{eq:seq}.
    Since $H_nRx-H_nR'x=(1-\frac1n)(Rx-R'x)$ and $H_nRx-Rx=\frac1n(x-Rx)$, we get
    $$
        \gamma_n\le\Bigl(1-\frac1n\Bigr)^2\gamma_{n-1}+\frac{D_p^2}{n^2}\le\Bigl(\frac{n-1}{n^2}+\frac1{n^2}\Bigr)D_p^2=\frac{D_p^2}n
    $$
    if $\gamma_{n-1}\le D_p^2/(n-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
    Let $\mu=\lim_{n\to\cU}\mu_n$ in the weak* topology of measures on $K^K$.
    Let $x\in K$, $p\in\cP$, and let $\varphi\in X'$ satisfy $\abs\varphi\le p$.
    The function $F(R)=\varphi(Rx)$ is continuous on $K^K$ and $\abs{F(R)-F(R')}\le p(Rx-R'x)$.
    By Lemma~\ref{lem:variance}, $\Var_{\mu_n}F\le D_p^2/n$, so $\Var_\mu F=0$.
    Hence $F$ is constant on the support of $\mu$.
    By Lemma~\ref{lem:seminorms} and since $\cP$ separates points, such functions separate the points of $K^K$.
    Thus $\mu=\delta_{R_K}$ for some $R_K\in K^K$.

    The measure $\mu$ is invariant, so $T_sR_K=R_K$ for all $s$, that is, $R_K$ maps $K$ into $\Fix S$.
    Let $C\subseteq K^K$ be a closed convex invariant set which contains $\id$.
    Then $H_n(C)\subseteq C$, so all $\mu_n$ are concentrated on $C$, and $R_K\in C$.
    We use this for three sets.
    With $C=\{R:Rx=x\text{ for all }x\in\Fix S\}$ we see that $R_K$ is a retraction onto $\Fix S$, which is therefore nonempty.
    With $C=\{R:R(D)\subseteq D\}$, where $D$ is a closed convex invariant subset of $K$, we get $R_K(D)\subseteq D$.
    If all $T_s$ are affine, we may take for $C$ the set of affine maps.
    By Lemma~\ref{lem:lipschitz} and lower semicontinuity,
    $$
        p(R_Kx-R_Ky)^2\le\lim_{n\to\cU}\int p(Rx-Ry)^2\,d\mu_n(R)\le p(x-y)^2.
    $$

    Finally, we use the same $m_0$, $\cU$ and $\mathcal V$ for all actions under consideration.
    Let $U\colon K\to L$ be as in the theorem, and let $\mu_n^x$ be the image of $\mu_n$ under $R\mapsto Rx$.
    Since evaluation at $x$ is equivariant, $\mu_1^x=A\delta_x$ and $\mu_n^x=A\bigl((h_{n,x})_\#\mu_{n-1}^x\bigr)$, where $h_{n,x}(z)=\frac1nx+(1-\frac1n)z$.
    Since $U$ is affine, $Uh_{n,x}=h_{n,Ux}U$, and since $U$ is equivariant, $U_\#A=AU_\#$.
    By induction $U_\#\mu_n^x$ is the corresponding measure for the point $Ux\in L$.
    Passing to the limit along $\cU$ we get $U(R_Kx)=R_L(Ux)$.
\end{proof}

\section{The limit semigroup}\label{sec:limit}

Let $S$ be right reversible and let the action be separately continuous.
Assume that for every $x,y\in K$, $p\in\cP$ and $\delta>0$ there is a closed left ideal $I$ with
$$
    p(T_sx-T_sy)\le p(x-y)+\delta\qquad(s\in I).
$$
This follows from asymptotic $\cP$-nonexpansiveness.
It also follows from \eqref{eq:seq} with sequences depending on $p$, by taking $I=I_n$ in \eqref{eq:ideals} for large $n$ and using lower semicontinuity.
Closed left ideals of $S$ form a directed family with respect to reverse inclusion.
Define
$$
    J=\bigcap\bigl\{\overline{\{T_s:s\in I\}}:I\text{ a closed left ideal of }S\bigr\}\subseteq K^K.
$$

\begin{lemma}\label{lem:J}
    The set $J$ is nonempty and compact, and has the following properties.
    \begin{enumerate}
        \item[(i)] Every $v\in J$ is $\cP$-nonexpansive.
        \item[(ii)] $T_sv\in J$ and $vw\in J$ for $s\in S$ and $v,w\in J$, and for every $w\in J$ the map $v\mapsto vw$ is continuous.
        \item[(iii)] For every $v\in J$ there is a net $(s_\alpha)$ in $S$ which is eventually in every closed left ideal and satisfies $T_{s_\alpha}\to v$ pointwise.
        \item[(iv)] $\Fix S=\{x\in K:vx=x\text{ for all }v\in J\}$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    By right reversibility and compactness $J\ne\emptyset$.

    (i) Given $x,y,p,\delta$, take $I$ as above.
    The set of $R\in K^K$ with $p(Rx-Ry)\le p(x-y)+\delta$ is closed and contains $T_s$ for $s\in I$, so it contains $J$.
    Let $\delta$ decrease to zero.

    (iii) Index the net by pairs $(I,O)$, where $I$ is a closed left ideal and $O$ is a neighborhood of $v$, ordered by reverse inclusion in both coordinates.
    Choose $s_{(I,O)}\in I$ with $T_{s_{(I,O)}}\in O$.

    (ii) With a net as in (iii), $T_sv=\lim_\alpha T_{ss_\alpha}$, and $ss_\alpha$ is eventually in every closed left ideal.
    Hence $T_sv\in J$.
    Moreover, $vw=\lim_\alpha T_{s_\alpha}w$ is a limit of elements of the closed set $J$.
    Continuity of $v\mapsto vw$ is clear for the topology of pointwise convergence.

    (iv) If $T_sx=x$ for all $s$, then $vx=x$ for $v\in J$.
    Conversely, if $x$ is fixed by $J$ and $v\in J$, then $T_sx=T_svx=x$ because $T_sv\in J$.
\end{proof}

Thus $J$ is a compact right topological semigroup of nonexpansive maps, although the maps $T_s$ themselves need not be nonexpansive.
The elements of $J$ need not be continuous.
Let $\cR$ be the set of all $\cP$-nonexpansive maps $R\colon K\to K$ which fix every point of $\Fix S$ and map every closed convex invariant subset of $K$ into itself.
It is a closed convex subset of $K^K$ and $\id\in\cR$.
By Lemma~\ref{lem:J}, $vR\in\cR$ for $v\in J$ and $R\in\cR$.
For $R\in\cR$ the set $JR=\{vR:v\in J\}$ is compact, and $T_s(JR)\subseteq JR$.

The next lemma uses DeMarr's argument \cite{DeMarr1963} in the space of maps, as Bruck did for nonexpansive actions \cite{Bruck1974}.
We say that $B\subseteq K^K$ is \emph{totally bounded} if it is totally bounded for every pseudometric $p_x$, $p\in\cP$, $x\in K$.

\begin{lemma}\label{lem:criterion}
    Suppose that for every $R\in\cR$ there is a nonempty totally bounded set $B\subseteq JR$ with $B\subseteq vB$ for all $v\in J$.
    Then $\cR$ contains a retraction of $K$ onto $\Fix S$.
\end{lemma}

\begin{proof}
    By Zorn's lemma there is a minimal element $C$ in the family of all nonempty closed convex subsets of $\cR$ with $vC\subseteq C$ for all $v\in J$.
    Let $R\in C$ and let $B\subseteq JR\subseteq C$ be as in the assumption.

    Suppose that $B$ has more than one element.
    Then there are $p\in\cP$ and $x\in K$ such that $d=\sup\{p_x(R'-R''):R',R''\in B\}$ is positive, and $d<\infty$ by Lemma~\ref{lem:seminorms}.
    Choose $R_1,\dots,R_k\in B$ such that every $R'\in B$ satisfies $p_x(R'-R_i)\le d/2$ for some $i$, and put $R_0=\frac1k\sum_iR_i\in C$.
    Then $p_x(R_0-R')\le r:=\bigl(1-\frac1{2k}\bigr)d$ for all $R'\in B$.
    The set
    $$
        C_0=\{P\in C:p_x(P-R')\le r\text{ for all }R'\in B\}
    $$
    is closed and convex and contains $R_0$.
    Let $P\in C_0$, $v\in J$ and $R'\in B$.
    Since $B\subseteq vB$, we have $R'=vR''$ for some $R''\in B$, so $p_x(vP-R')=p(vPx-vR''x)\le p(Px-R''x)\le r$.
    Hence $vC_0\subseteq C_0$ and $C_0=C\supseteq B$ by minimality.
    This gives $d\le r<d$, a contradiction.

    Thus $B=\{R_0\}$ for some $R_0\in\cR$ with $vR_0=R_0$ for all $v\in J$.
    By Lemma~\ref{lem:J}(iv), $R_0$ maps $K$ into $\Fix S$, and it fixes $\Fix S$ pointwise.
\end{proof}

\section{Distal actions}\label{sec:distal}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
    We verify the assumption of Lemma~\ref{lem:criterion}.
    Let $R\in\cR$.
    By Zorn's lemma, $JR$ contains a minimal nonempty closed invariant set $Y$, where invariance refers to the maps $R'\mapsto T_sR'$.
    We show that $B=Y$ has the required properties.
    For $R'\in Y$ the set $JR'$ is closed, invariant and contained in $\overline{\{T_sR':s\in S\}}\subseteq Y$, so $JR'=Y$.
    For $x\in K$ the set $Y_x=\{R'x:R'\in Y\}\subseteq K$ is a minimal nonempty closed invariant subset of $K$, and therefore $\{T_sw:s\in S\}$ is dense in $Y_x$ for every $w\in Y_x$.

    \emph{Idempotents of $J$ act trivially on $Y$.}
    Let $u\in J$ with $uu=u$, let $R'\in Y$ and $x\in K$, and put $a=R'x$, $b=ua$.
    Then $ua=ub=b$.
    Let $T_{s_\alpha}\to u$ pointwise, so that $T_{s_\alpha}a\to b$ and $T_{s_\alpha}b\to b$.
    Let $p\in\cP$ and $\eps>0$.
    Since $K$ is $\cP$-fragmented, $Y_x$ has a nonempty relatively open subset $V$ with $\diam_pV\le\eps$, and $T_sb\in V$ for some $s\in S$.
    As $T_s$ is continuous, $T_{ss_\alpha}a$ and $T_{ss_\alpha}b$ belong to $V$ for some $\alpha$.
    Thus $\inf_{t\in S}p(T_ta-T_tb)=0$ for every $p\in\cP$, and $a=b$ since the action is distal.
    Hence $uR'=R'$.

    \emph{Every $v\in J$ maps $Y$ onto $Y$ and preserves all $p_x$ on $Y$.}
    By the structure theorem for compact right topological semigroups \cite[Chapter~2]{HindmanStrauss2012}, $J$ has a closed minimal left ideal $L$ containing an idempotent $e$.
    Let $v\in J$.
    Then $J(ve)$ is a left ideal contained in $L$, so $J(ve)=L\ni e$ and $qve=e$ for some $q\in J$.
    Since $e$ is the identity on $Y$, the restriction of $qv$ to $Y$ is the identity.
    Applying this to $q$, we find $q'\in J$ such that $q'q$ is the identity on $Y$.
    On $Y$ we therefore have $q'=q'qv=v$ and $vq=q'q=\id$, so $v$ is a bijection of $Y$ with inverse $q$.
    Both $v$ and $q$ do not increase $p_x$ by Lemma~\ref{lem:J}(i), so $v$ preserves $p_x$ on $Y$.
    In particular $vY=Y$.
    The same is true for the maps $T_s$, because $T_sR'=(T_se)R'$ for $R'\in Y$ and $T_se\in J$.

    \emph{$Y$ is totally bounded.}
    Let $p\in\cP$, $x\in K$ and $\eps>0$.
    There is a nonempty relatively open $V\subseteq Y_x$ with $\diam_pV\le\eps$.
    The set $W=\{R'\in Y:R'x\in V\}$ is nonempty, relatively open in $Y$, and its diameter for $p_x$ is at most $\eps$.
    By minimality the open sets $\{R'\in Y:T_sR'\in W\}$, $s\in S$, cover $Y$, and finitely many of them suffice.
    Each has diameter at most $\eps$ for $p_x$, because $T_s$ preserves $p_x$ on $Y$.
\end{proof}

\section{Reversible semigroups and the sequence condition}\label{sec:reversible}

Without distality the maps in $J$ need not be injective on a minimal set.
The set $B$ is now obtained from left reversibility.
Parts (a) and (b) below are known \cite[Lemma~3.4]{LauZhang2012}, and we include the short proof.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
    We prove the more general assertion, which implies the first by Section~\ref{sec:prelim} and the observation after Theorem~\ref{thm:A}.
    In particular $S$ is right reversible.
    Let $R\in\cR$.
    We verify the assumption of Lemma~\ref{lem:criterion}.

    \emph{(a) There is a nonempty closed $B\subseteq JR$ with $B\subseteq T_tB$ for all $t\in S$.}
    Put $Z=JR$.
    Let $s,t\in S$ and let $u\in\overline{sS}\cap\overline{tS}$.
    If $u=\lim_\alpha sb_\alpha$ and $z\in Z$, then $T_uz=\lim_\alpha T_sT_{b_\alpha}z\in T_sZ$.
    Hence $T_uZ\subseteq T_sZ\cap T_tZ$, and the compact sets $T_sZ$ form a directed family.
    Let $B=\bigcap_{s\in S}T_sZ\ne\emptyset$.
    If $y\in B$ and $t\in S$, then $y\in T_{ts}Z=T_t(T_sZ)$ for every $s$, so the compact sets $\{z\in T_sZ:T_tz=y\}$ are nonempty and directed.
    They have a common point $z\in B$, and $T_tz=y$.

    \emph{(b) We may take $B$ minimal among such sets.}
    If $(B_i)$ is a chain of nonempty closed sets with $B_i\subseteq T_tB_i$ for all $t$, then the same compactness argument shows that $\bigcap_iB_i$ has this property.
    Now apply Zorn's lemma.

    From now on $B$ is minimal, and we fix $p\in\cP$, $x\in K$ and $\eps>0$.
    We call a set $W\subseteq K^K$ \emph{tame} if there are a finite cover $W=W_1\cup\dots\cup W_k$ and a closed left ideal $I$ such that every set $T_sW_i$, $s\in I$, $i\le k$, has diameter at most $\eps$ for $p_x$.
    Subsets and finite unions of tame sets are tame, since finitely many closed left ideals have a common closed left ideal.

    \emph{(c) If $W$ is tame and $t\in S$, then $T_tW$ is tame.}
    Let $W_i$ and $I$ be as in the definition.
    The set $I'=\{s\in S:st\in I\}$ is closed, and it is a left ideal, nonempty because $I$ meets $St$.
    For $s\in I'$ the sets $T_s(T_tW_i)=T_{st}W_i$ have diameter at most $\eps$.

    \emph{(d) Every nonempty relatively open $O\subseteq B$ contains a nonempty relatively open tame set.}
    The set $\{R'x:R'\in\overline O\}$ is closed in $K$, so by fragmentation there is an open $U\subseteq X$ such that $V=\{R'\in O:R'x\in U\}$ is nonempty and has diameter at most $\eps/4$ for $p_x$.
    Here we use that $O$ is dense in $\overline O$.
    By lower semicontinuity the diameter of $\overline V$ is at most $\eps/4$.
    Take a sequence in \eqref{eq:seq} for this $p$, form $I_n$ as in \eqref{eq:ideals}, and put
    $$
        E_n=\bigl\{(P,P')\in\overline V\times\overline V:p_x(T_sP-T_sP')\le\eps/2\text{ for all }s\in I_n\bigr\}.
    $$
    These sets are closed.
    For each $P,P'\in\overline V$, condition \eqref{eq:seq} at $Px,P'x$ gives
    $$
        p_x(T_{sa_j}P-T_{sa_j}P')\le p_x(P-P')+\eps/4\le\eps/2
    $$
    for all $s\in S$ and all $j$ sufficiently large.
    By lower semicontinuity the estimate extends to $I_n$ for some $n$, so the sets $E_n$ cover $\overline V\times\overline V$.
    By Baire's theorem some $E_n$ contains a product of nonempty relatively open subsets $U_1,U_2$ of $\overline V$.
    Fix $P'\in U_2$.
    For $s\in I_n$ all points of $T_sU_1$ are within $\eps/2$ of $T_sP'$ for $p_x$, so $U_1$ is tame.
    Finally, $U_1\cap V$ is nonempty and relatively open in $B$.

    \emph{(e) $B$ is tame.}
    Let $G$ be the union of all relatively open tame subsets of $B$, and let $P=B\setminus G$.
    By (d) $G\ne\emptyset$, so $P\ne B$.
    We claim that $P\subseteq T_tP$ for every $t\in S$.
    Otherwise there is $y\in P$ such that the compact set $\{z\in B:T_tz=y\}$ is contained in $G$.
    It is covered by finitely many relatively open tame sets, whose union $W$ is tame and relatively open in $B$.
    The compact set $T_t(B\setminus W)$ does not contain $y$, so $O=B\setminus T_t(B\setminus W)$ is a relatively open neighborhood of $y$ in $B$.
    Since $O\subseteq B\subseteq T_tB$, we have $O\subseteq T_tW$, and $O$ is tame by (c).
    This contradicts $y\notin G$.
    By the claim and the minimality of $B$ we have $P=\emptyset$.
    By compactness $B$ is a finite union of tame sets.

    \emph{(f) $B$ is totally bounded.}
    Let $W_1,\dots,W_k$ and $I$ be as in the definition of a tame set for $W=B$, and let $s\in I$.
    Then $B\subseteq T_sB=\bigcup_iT_sW_i$, so $B$ is covered by $k$ sets of diameter at most $\eps$ for $p_x$.
    Here $p,x,\eps$ are arbitrary.

    \emph{(g) $B\subseteq vB$ for every $v\in J$.}
    Let $R'\in B$, let $(s_\alpha)$ be a net as in Lemma~\ref{lem:J}(iii), and let $\cU$ be an ultrafilter on its index set which contains all tails.
    Choose $z_\alpha\in B$ with $T_{s_\alpha}z_\alpha=R'$ and put $z=\lim_{\alpha\to\cU}z_\alpha\in B$.
    We show that $vz=R'$.
    Let $p,x,\eps$ be arbitrary, and let $W_i$ and $I$ be as in (f).
    There is $i$ with $z_\alpha\in W_i$ for $\cU$-almost all $\alpha$, and then $z\in\overline{W_i}$.
    For $s\in I$ the diameter of $T_s\overline{W_i}$ for $p_x$ is at most $\eps$, since $T_s$ is continuous and $p_x$ is lower semicontinuous.
    Hence $p_x(R'-T_{s_\alpha}z)=p_x(T_{s_\alpha}z_\alpha-T_{s_\alpha}z)\le\eps$ for $\cU$-almost all $\alpha$.
    As $T_{s_\alpha}z\to vz$, we get $p_x(R'-vz)\le\eps$.
    Since $\cP$ separates points, $vz=R'$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:question}]
    Part (i) is Theorem~\ref{thm:B}, applied in example (b) and in example (c) of the setting.
    In (ii) the counterexample is Theorem~\ref{thm:D}, where $Q$ is norm separable and $S$ is separable, and the positive part is Theorem~\ref{thm:C}.
    Part (iii) is Theorem~\ref{thm:A}.
\end{proof}

\section{A reversible semigroup without common fixed points}\label{sec:counterexample}

We now construct the example in Theorem~\ref{thm:D}.
The semigroup is large enough to interpolate arbitrary maps on finite sets, which makes all right ideals dense, and all its elements are injective outside small sets, which makes closed left ideals intersect.

Let $Q'=\prod_{i\ge1}[0,2^{-i}]$ and $Q=[0,1]\times Q'$, considered as norm compact convex subsets of $\ell^2$.
Put $E=\{0\}\times Q'\subset Q$, and let $H(Q)$ be the group of homeomorphisms of $Q$.
We use the following results of Keller \cite{Keller1931} and Anderson \cite{Anderson1967}, in the formulations recalled by Niemiec \cite[Theorem~2.1 and p.~1]{Niemiec2011}.
\begin{enumerate}
    \item[(K)] Every infinite-dimensional compact convex subset of $\ell^2$ is homeomorphic to $Q$.
    \item[(Z)] Every homeomorphism between two $Z$-sets in $Q$ extends to an element of $H(Q)$.
\end{enumerate}
A closed set $A\subset Q$ is a \emph{$Z$-set} if the identity of $Q$ is a uniform limit of continuous maps $Q\to Q\setminus A$.
If $g_n$ are such approximations to the identity and $f\colon Q\to Q$ is continuous, then $g_n\circ f$ converges uniformly to $f$ and avoids $A$.
Closed subsets of $Z$-sets and images of $Z$-sets under homeomorphisms of $Q$ are $Z$-sets.
If $A$ and $A'$ are $Z$-sets, so is $A\cup A'$, because a map with values in $Q\setminus A$ stays at a positive distance from $A$ and can be approximated by maps with values in $Q\setminus A'$.
The set $E$ is a $Z$-set, as the maps $(t,q)\mapsto(\max(t,\delta),q)$ show.
Points are $Z$-sets, because one can replace a coordinate with a large index by a constant different from the corresponding coordinate of the point.
Hence finite sets are $Z$-sets, and by (Z) every bijection between finite subsets of $Q$ extends to an element of $H(Q)$.

\begin{lemma}\label{lem:push}
    For every $Z$-set $A\subset Q$ there is $h\in H(Q)$ with $h(A)\subseteq E$.
\end{lemma}

\begin{proof}
    Every compact metrizable space embeds into $E\cong Q$.
    The image of $A$ is a closed subset of $E$, hence a $Z$-set in $Q$, and (Z) applies.
\end{proof}

The set $P=\{(t,tq):t\in[0,1],\ q\in Q'\}$ is compact, and it is convex, since for $t,t'\ge0$ with $t+t'>0$ and $q,q'\in Q'$ the point $(tq+t'q')/(t+t')$ belongs to $Q'$.
By (K) there is a homeomorphism $\kappa\colon P\to Q$.
Define
$$
    c\colon Q\to Q,\qquad c(t,q)=\kappa(t,tq).
$$
This is a continuous surjection which maps $E$ to the single point $e=\kappa(0,0)$ and restricts to a homeomorphism of $Q\setminus E$ onto $Q\setminus\{e\}$.

\begin{lemma}\label{lem:preimage}
    If $A\subset Q$ is a $Z$-set, then $c^{-1}(A)\cup E$ is a $Z$-set.
\end{lemma}

\begin{proof}
    Let $\delta\in(0,1)$ and $f(t,q)=(\max(t,\delta),q)$.
    Then $cf(Q)$ is a compact subset of $Q\setminus\{e\}$.
    Let $g_n\colon Q\to Q\setminus A$ be continuous maps which converge uniformly to the identity, and let $M$ be a compact neighborhood of $cf(Q)$ in $Q\setminus\{e\}$.
    For large $n$ the map $g_ncf$ has values in $M\setminus A$, and $c^{-1}$ is uniformly continuous on $M$.
    Hence the maps $c^{-1}g_ncf\colon Q\to Q$ converge uniformly to $f$.
    They avoid $E$ and $c^{-1}(A)$, and $f$ is uniformly close to the identity if $\delta$ is small.
\end{proof}

Let $S$ be the semigroup generated by $H(Q)\cup\{c\}$ under composition, with the topology of pointwise convergence on $Q$.
All its elements are continuous surjections of $Q$.
For $s\in S$ let $N(s)$ be the set of all $x\in Q$ such that $s(x)=s(x')$ for some $x'\ne x$.

\begin{lemma}\label{lem:S}
    The semigroup $S$ has the following properties.
    \begin{enumerate}
        \item[(i)] For every finite $F\subset Q$ and every map $f\colon F\to Q$ there is $t\in S$ with $t|_F=f$.
        \item[(ii)] For every $s\in S$ the set $N(s)$ is contained in a $Z$-set.
        \item[(iii)] For all $s,t\in S$ there is $q\in S$ which is constant on every fiber of $s$ and on every fiber of $t$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    (i) Let $F_1,\dots,F_k$ be the fibers of $f$.
    There is $h\in H(Q)$ which maps $F_1$ into $E$ and $F\setminus F_1$ into $Q\setminus E$.
    Then $ch$ is constant on $F_1$ and maps the points of $F\setminus F_1$ to distinct points different from $ch(F_1)$.
    Repeating this with the images of $F_2,\dots,F_k$, we find $t'\in S$ such that the fibers of $t'|_F$ are $F_1,\dots,F_k$.
    Some $h'\in H(Q)$ maps the point $t'(F_i)$ to $f(F_i)$ for all $i$, and $t=h't'$ has the required property.

    (ii) We have $N(h)=\emptyset$ for $h\in H(Q)$ and $N(c)=E$.
    If $s=s'g$ with $s'\in S$ and $g\in H(Q)\cup\{c\}$, then $N(s)\subseteq g^{-1}(N(s'))\cup N(g)$.
    By Lemma~\ref{lem:preimage} the claim follows by induction on the length of a word representing $s$.

    (iii) By (ii) the set $N(s)\cup N(t)$ is contained in a $Z$-set, and by Lemma~\ref{lem:push} there is $h\in H(Q)$ which maps it into $E$.
    Then $q=ch$ is constant on $N(s)\cup N(t)$.
    Every fiber of $s$ with more than one point is contained in $N(s)$, and similarly for $t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
    For fixed $t\in S$ the maps $s\mapsto st$ and $s\mapsto ts$ are continuous for the topology of pointwise convergence, the latter because $t$ is continuous.
    Hence $S$ is a semitopological semigroup, and its action on $Q$ is separately continuous.
    The space of continuous maps $Q\to Q$ with the uniform metric is separable and metrizable, so $S$ is separable in the uniform metric and also in the weaker topology of pointwise convergence.

    \emph{$S$ is left reversible.}
    We show that $sS$ is dense in $S$ for every $s\in S$, so that $S$ is the only closed right ideal.
    Let $r\in S$ and let $F\subset Q$ be finite.
    Since $s$ is surjective, there is $f\colon F\to Q$ with $s(f(x))=r(x)$ for $x\in F$.
    By Lemma~\ref{lem:S}(i) there is $t\in S$ with $t|_F=f$, and then $st=r$ on $F$.

    \emph{$S$ is right reversible.}
    A closed left ideal contains $\overline{Ss}$ for each of its elements $s$, so it suffices to show that $\overline{Ss}\cap\overline{St}\ne\emptyset$ for all $s,t\in S$.
    Let $q$ be as in Lemma~\ref{lem:S}(iii), and let $F\subset Q$ be finite.
    Since $q$ is constant on the fibers of $s$, there is a map $f\colon s(F)\to Q$ with $f(s(x))=q(x)$ for $x\in F$.
    By Lemma~\ref{lem:S}(i) there is $r\in S$ with $r|_{s(F)}=f$, and then $rs=q$ on $F$.
    Thus $q\in\overline{Ss}$, and similarly $q\in\overline{St}$.

    \emph{Pairs and fixed points.}
    For $x,y\in Q$ the set $I=\{s\in S:sx=sy\}$ is closed, $SI\subseteq I$, and $I\ne\emptyset$ by Lemma~\ref{lem:S}(i).
    Since $H(Q)\subseteq S$ acts transitively on $Q$, there is no common fixed point.

    \emph{Products near the identity.}
    For every neighborhood $U$ of $\id$ in $S$, the set $UU$ is dense in $S$.
    Indeed, choose a finite $F\subset Q$ and open neighborhoods $U_x$ of $x$ for $x\in F$ such that $r\in S$ belongs to $U$ whenever $rx\in U_x$ for all $x\in F$.
    Fix $t\in S$ and a finite $A\subset Q$.
    For $x\in A\cup F$ choose distinct points $z_x$ outside $F$, with $z_x\in U_x$ for $x\in F$.
    This is possible since every nonempty open subset of $Q$ is infinite.
    By Lemma~\ref{lem:S}(i) choose $r\in S$ with $rx=z_x$ on $A\cup F$, and $h\in S$ fixing $F$ pointwise with $h z_x=tx$ for $x\in A$.
    Then $h,r\in U$ and $hr$ agrees with $t$ on $A$.

    Let $f\in\LUC(S)$ and $\eps>0$.
    Take $U$ so small that $\abs{f(r)-f(\id)}<\eps$ for $r\in U$ and $\abs{f(hr)-f(r)}<\eps$ for $h\in U$, $r\in S$.
    Then $\abs{f-f(\id)}\le2\eps$ on $UU$ and by continuity on $S$.
    The same argument for $f\in\RUC(S)$ uses $\abs{f(hr)-f(h)}<\eps$ for $r\in U$, $h\in S$.
    This proves (iii).
\end{proof}

\begin{remark}\label{rem:type}
    In the norm case the condition of \cite[Definition~2.1]{SaGoFo2018} asks, for each $x,y$ and $\delta>0$, for a left ideal $I$ and a right ideal $J$ with
    $$
        \norm{sx-sty}\le\norm{x-ty}+\delta\qquad(s\in I,\ t\in J).
    $$
    In our example $Jy=Q$ for every $y$.
    Indeed, for $a\in J$ we have $aS\subseteq J$, $Sy=Q$ and $aQ=Q$.
    The estimate would therefore hold with every $z\in Q$ in place of $ty$.

    Fix $x\in Q$, an arbitrary left ideal $I$ and $0<\delta<\eta<\diam Q$.
    Take $s\in I$.
    The surjection $s$ is injective outside a $Z$-set, and $Z$-sets have empty interior, so $s$ is not constant on any neighborhood of $x$.
    Choose $z$ with $\norm{x-z}<\eta-\delta$ and $sz\ne sx$.
    Some $h\in H(Q)$ maps $sx$ and $sz$ to points of distance greater than $\eta$.
    Since $hs\in I$, this contradicts the required estimate.

    No sequence $(a_j)$ satisfies \eqref{eq:seq} for the norm.
    Indeed, $\bigcup_jN(a_j)$ is meagre by Lemma~\ref{lem:S}(ii).
    Choose distinct $x,y$ outside this union at distance less than $\diam Q$.
    For every $j$ the pair $a_jx,a_jy$ is distinct, so the supremum in \eqref{eq:seq} equals $\diam Q$ by interpolation.
    Property (B) fails as well.
    Take $a\in S$ with $ax\ne x$ and a constant net of maps fixing $x$ and moving $ax$, supplied by Lemma~\ref{lem:S}(i).
\end{remark}

\begin{remark}\label{rem:mean}
    Joint continuity would put every function $s\mapsto F(sx)$, $F\in C(Q)$, in $\LUC(S)$ by the argument of Section~\ref{sec:amenable}.
    This is impossible by Theorem~\ref{thm:D}(iii), since $Sx=Q$.
    In fact there is no left invariant mean on the space of all bounded continuous functions on $S$.
    Applied to the functions $s\mapsto F(sx)$ with $F\in C(Q)$, such a mean would give a Borel probability measure $\mu$ on $Q$ invariant under $H(Q)$.
    There are infinitely many pairwise disjoint $Z$-sets homeomorphic to $E$.
    For example, prescribe all even coordinates $q_{2i}=a\,2^{-2i}$ of $q\in Q'$ and leave the other coordinates free, using a different $a\in[0,1]$ for each set.
    Changing one sufficiently late even coordinate to a different constant shows that each set is a $Z$-set.
    Hence $\mu(E)=0$ by (Z), and similarly $\mu(\{1\}\times Q')=0$.
    The sets $[0,\eps]\times Q'$, $0<\eps<1$, are images of each other under $H(Q)$, so they have the same measure.
    Letting $\eps\to0$ we see that this measure is $0$, and letting $\eps\to1$ we get $\mu(Q)=0$, a contradiction.
\end{remark}

\section{Why a sequence is needed in the averaging argument}\label{sec:sequence}

The proof of Theorem~\ref{thm:A} rests on Lemma~\ref{lem:cost}, that is, on the fact that averaging does not increase the mean of $p(x-y)^2$ with respect to any measure on pairs.
We show that this fails for amenable right reversible semigroups without a cofinal sequence, even if every pair of points is eventually identified.
The space in the example is not convex, so it does not decide the remaining part of the question.

\begin{proposition}\label{prop:cantor}
    There is a discrete, left amenable and right reversible semigroup $S$ of continuous surjections of a compact metrizable space $X$ such that $\{s\in S:sx=sy\}$ is a left ideal for all $x,y\in X$, there is an $S$-invariant Borel probability measure on $X$ which is not a Dirac measure, and $S$ has no common fixed point.
\end{proposition}

If $S$ has a cofinal sequence $(a_j)$, this is impossible.
Indeed, let $d$ be a metric on $X$ and let $\mu$ be an invariant probability measure.
Then
$$
    \iint d(x,y)\,d\mu(x)\,d\mu(y)=\iint d(a_jx,a_jy)\,d\mu(x)\,d\mu(y)\to0
$$
by dominated convergence, so $\mu$ is a Dirac measure at a common fixed point.

\begin{proof}
    Let $X=\{0,1\}^{\{0,1,2,\dots\}}$ with coordinatewise addition modulo $2$, and let $\sigma$ be the shift $(\sigma x)_i=x_{i+1}$.
    Let $G$ be the group of all automorphisms of the compact group $X$ of the form $1+f$, where $f$ is a continuous endomorphism with finite image.
    We collect some properties.

    (1) \emph{$G$ is locally finite.}
    If $1+f_1,\dots,1+f_n\in G$, let $W$ be the finite group generated by the images of the $f_i$ and let $V=\bigcap_i\ker f_i$, an open subgroup of finite index.
    All products of the given elements have the form $1+f$ with $f(X)\subseteq W$ and $f(V)=0$, and there are only finitely many such $f$.

    (2) \emph{Every isomorphism $\alpha\colon N\to N'$ between finite subgroups of $X$ extends to an element of $G$.}
    Let $W=N+N'$.
    Choose a projection onto finitely many coordinates which is injective on $W$.
    The preimage of a linear complement of the projected $W$ is a closed subgroup $C$ with $X=W\oplus C$.
    Now $\alpha$ extends to an automorphism of the finite vector space $W$ over the field with two elements.
    Extend it by the identity on $C$.

    (3) \emph{For $h\in G$ and $l\ge0$ there is $h'\in G$ with $h\sigma^l=\sigma^lh'$.}
    Let $h'$ act as the identity on the first $l$ coordinates and as $h$ on the remaining ones.

    By (3) the set $M=\{\sigma^kh:k\ge0,\ h\in G\}$ is a semigroup of continuous surjective endomorphisms of $X$ with finite kernels.
    Let $S$ be the semigroup of all maps $x\mapsto mx+b$ with $m\in M$ and $b\in X$, with the discrete topology.

    \emph{Pairs, measure and fixed points.}
    If $x\ne y$, then by (2) there is $h\in G$ which maps $x-y$ to $(1,0,0,\dots)$, and $\sigma hx=\sigma hy$.
    So $\{s:sx=sy\}$ is nonempty, and clearly it is a left ideal.
    Haar measure is invariant under translations and under continuous surjective endomorphisms.
    There is no fixed point, because $S$ contains all translations.

    \emph{Right reversibility.}
    First we show that for $m_1,m_2\in M$ there are $n_1,n_2\in M$ with $n_1m_1=n_2m_2$.
    Let $m_i=\sigma^{l_i}h_i$ and $N=\ker m_1+\ker m_2$.
    Choose $k\ge\max(l_1,l_2)$ with $2^k\ge\abs N$.
    By (2) there is $h\in G$ with $h(N)\subseteq\ker\sigma^k$, and we put $q=\sigma^kh$.
    We claim that $q=n_im_i$ with $n_i\in M$.
    Let $l=l_i$ and $g=hh_i^{-1}$, so that $g(\ker\sigma^l)=h(\ker m_i)\subseteq\ker\sigma^k$.
    Extend the isomorphism $g(z)\mapsto z$, $z\in\ker\sigma^l$, to an automorphism of $\ker\sigma^k$, and let $\beta\in G$ be its extension by the identity on the group of all $x$ whose first $k$ coordinates vanish.
    Then $\sigma^k\beta=\sigma^k$, and $\beta g$ is the identity on $\ker\sigma^l$.
    Hence $\beta g$ induces an automorphism of $X/\ker\sigma^l\cong X$, that is, $\sigma^l\beta g=g'\sigma^l$ with $g'\in G$.
    It follows that
    $$
        q=\sigma^kgh_i=\sigma^k\beta gh_i=\sigma^{k-l}\sigma^l\beta gh_i=\sigma^{k-l}g'\sigma^lh_i=\sigma^{k-l}g'm_i.
    $$
    Now let $s_i(x)=m_ix+b_i$ be elements of $S$.
    With $t_i(x)=n_ix+n_ib_i$ we get $t_1s_1=q=t_2s_2$.

    \emph{Left amenability.}
    Let $\lambda$ be a left invariant mean on $\ell^\infty(G)$, which exists by (1), and let $\mathrm{Lim}$ be a Banach limit.
    For bounded $f$ on $M$ put $m_M(f)=\mathrm{Lim}_l\,\lambda_h(f(\sigma^lh))$.
    If $t=\sigma^kg$ with $g\in G$, then by (3) $t\sigma^lh=\sigma^{k+l}g'h$ with $g'\in G$ depending on $l$, so $\lambda_h(f(t\sigma^lh))=\lambda_h(f(\sigma^{k+l}h))$ and $m_M(f(t\,\cdot))=m_M(f)$.
    Thus $M$ is left amenable.
    The translation invariant means on $\ell^\infty(X)$ form a nonempty weak* compact convex set.
    If $\theta$ is such a mean and $m\in M$, then $F\mapsto\theta(F\circ m)$ is again translation invariant, because $m$ is surjective.
    This defines an affine and weak* continuous action of $M$, and by Day's theorem \cite{Day1961} it has a fixed point $\theta$.
    For bounded $f$ on $S$ write $f(b,m)$ for the value at $x\mapsto mx+b$ and put
    $$
        \Theta(f)=(m_M)_{m'}\bigl(\theta_{b'}(f(b',m'))\bigr).
    $$
    The product of $x\mapsto mx+b$ and $x\mapsto m'x+b'$ is $x\mapsto mm'x+mb'+b$.
    Since $\theta_{b'}(f(mb'+b,mm'))=\theta_{b'}(f(b',mm'))$, the mean $\Theta$ is left invariant.
\end{proof}

In terms of Lemma~\ref{lem:cost}, let $\nu$ be the Haar measure of $X\times X$, let $d$ be a metric on $X$ and let $G(x,y)=d(x,y)^2$.
For each pair the function $s\mapsto G(sx,sy)$ vanishes on a left ideal.
Nevertheless every average of the measures $(s\times s)_\#\nu=\nu$ equals $\nu$, and it has the same positive cost.

\begin{question}
    Does the conclusion of Theorem~\ref{thm:A} hold for all jointly continuous asymptotically $\cP$-nonexpansive actions of right reversible left amenable semigroups on compact convex sets?
\end{question}

By Theorems~\ref{thm:A} and~\ref{thm:B}, a counterexample would require a semigroup without a cofinal sequence and, on a $\cP$-fragmented set, an action which is not distal.

\section{Partial formal verification}

The abstract part of Theorem~\ref{thm:D} has been verified in Lean~4 with Mathlib, in the ancillary file \texttt{E007Reversible.lean}.
It concerns a semigroup $S$ of surjections of a Hausdorff space $Q$ with at least two points which has properties (i) and (iii) of Lemma~\ref{lem:S}.
The file shows that every right ideal is dense in $S$ and that the closures of any two left ideals intersect in $S$ for the topology of pointwise convergence, that every pair of points is identified by some element of $S$, and that there is no common fixed point.
For (iii) the file proves density of products of two elements near the identity and constancy under either uniform translation estimate at the identity, assuming that $\id\in S$ and every nonempty open subset of $Q$ is infinite.
It also contains the recursion in the proof of Lemma~\ref{lem:variance}.
The verification does not cover the topology of the Hilbert cube, Lemma~\ref{lem:S} itself, or the proofs of Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:C}.
The ancillary script \texttt{check\_e007.py} gives finite tests with exact arithmetic, including tests of the factorizations in Proposition~\ref{prop:cantor}.


\begin{thebibliography}{99}
    \raggedright

    \bibitem{AmMeNa2016}
    M.~Amini, A.~Medghalchi and F.~Naderi,
    \emph{Semi-asymptotic non-expansive actions of semi-topological semigroups},
    Bull. Korean Math. Soc. \textbf{53} (2016), 39--48.

    \bibitem{AmDiNa2018}
    A.~Aminpour, A.~Dianatifar and R.~Nasr-Isfahani,
    \emph{Asymptotically non-expansive actions of strongly amenable semigroups and fixed points},
    J. Math. Anal. Appl. \textbf{461} (2018), 364--377.

    \bibitem{Anderson1967}
    R.~D. Anderson,
    \emph{On topological infinite deficiency},
    Michigan Math. J. \textbf{14} (1967), 365--383.

    \bibitem{Boyce1969}
    W.~M. Boyce,
    \emph{Commuting functions with no common fixed point},
    Trans. Amer. Math. Soc. \textbf{137} (1969), 77--92.

    \bibitem{Bruck1974}
    R.~E. Bruck, Jr.,
    \emph{A common fixed point theorem for a commuting family of nonexpansive mappings},
    Pacific J. Math. \textbf{53} (1974), 59--71.

    \bibitem{Day1961}
    M.~M. Day,
    \emph{Fixed-point theorems for compact convex sets},
    Illinois J. Math. \textbf{5} (1961), 585--590.

    \bibitem{DeMarr1963}
    R.~DeMarr,
    \emph{Common fixed points for commuting contraction mappings},
    Pacific J. Math. \textbf{13} (1963), 1139--1141.

    \bibitem{HindmanStrauss2012}
    N.~Hindman and D.~Strauss,
    \emph{Algebra in the Stone--\v{C}ech compactification: Theory and applications},
    2nd ed., de Gruyter, Berlin, 2012.

    \bibitem{HolmesLau1971}
    R.~D. Holmes and A.~T. Lau,
    \emph{Asymptotically non-expansive actions of topological semigroups and fixed points},
    Bull. London Math. Soc. \textbf{3} (1971), 343--347.

    \bibitem{Huneke1969}
    J.~P. Huneke,
    \emph{On common fixed points of commuting continuous functions on an interval},
    Trans. Amer. Math. Soc. \textbf{139} (1969), 371--381.

    \bibitem{Keller1931}
    O.-H. Keller,
    \emph{Die Homoiomorphie der kompakten konvexen Mengen im Hilbertschen Raum},
    Math. Ann. \textbf{105} (1931), 748--758.

    \bibitem{Lau2010}
    A.~T.-M. Lau,
    \emph{Normal structure and common fixed point properties for semigroups of nonexpansive mappings in Banach spaces},
    Fixed Point Theory Appl. \textbf{2010} (2010), Article ID 580956.

    \bibitem{LauZhang2012}
    A.~T.-M. Lau and Y.~Zhang,
    \emph{Fixed point properties for semigroups of nonlinear mappings and amenability},
    J. Funct. Anal. \textbf{263} (2012), 2949--2977.

    \bibitem{MuoiWong2022}
    B.~N. Muoi and N.-C. Wong,
    \emph{Fixed point theorems of various nonexpansive actions of semitopological semigroups on weakly/weak* compact convex sets},
    Topol. Methods Nonlinear Anal. \textbf{59} (2022), 1047--1067,
    numbering as in \href{https://arxiv.org/abs/2006.15393v4}{arXiv:2006.15393v4}.

    \bibitem{Namioka1987}
    I.~Namioka,
    \emph{Radon--Nikodým compact spaces and fragmentability},
    Mathematika \textbf{34} (1987), 258--281.

    \bibitem{Niemiec2011}
    P. Niemiec,
    \emph{Functor of continuation in Hilbert cube and Hilbert space},
    Cent. Eur. J. Math. \textbf{12} (2014), 887--895,
    preprint \href{https://arxiv.org/abs/1107.1386v1}{arXiv:1107.1386v1}.

    \bibitem{SaGoFo2018}
    S.~Saeidi, F.~Golkar and A.~M. Forouzanfar,
    \emph{Existence of fixed points for asymptotically nonexpansive type actions of semigroups},
    J. Fixed Point Theory Appl. \textbf{20} (2018), Article 72.

    \bibitem{Wisnicki2026}
    A.~Wiśnicki,
    \emph{Minimizing the variance: from invariant measures to fixed points},
    preprint, \href{https://arxiv.org/abs/2612.23513v1}{arXiv:2612.23513v1} (2026).
\end{thebibliography}
\end{document}